\documentclass[11pt,letterpaper]{article}

\usepackage[letterpaper,margin=0.88in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{fancyhdr}
\usepackage{listings}

\definecolor{linkblue}{RGB}{20,72,125}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={A Lean Verified Derivation of Klein-Gordon and Schrodinger Limits from a Two Field C19 Lattice Action},
  pdfauthor={Greg D. Partin},
  pdfsubject={Formal mathematical physics, lattice field theory, and continuum limits},
  pdfkeywords={Lean 4, Klein-Gordon equation, Schrodinger equation, lattice field theory, C19 geometry, continuum limit}
}

\setlist[itemize]{leftmargin=1.6em,itemsep=0.2em,topsep=0.3em}
\setlist[enumerate]{leftmargin=1.8em,itemsep=0.25em,topsep=0.3em}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\PsiF}{\Psi}
\newcommand{\chiF}{\chi}
\newcommand{\dt}{\Delta t}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\order}[1]{\mathcal{O}\!\left(#1\right)}

\lstdefinestyle{leanstyle}{
  basicstyle=\ttfamily\small,
  frame=single,
  rulecolor=\color{black!20},
  backgroundcolor=\color{black!2},
  columns=fullflexible,
  breaklines=true,
  xleftmargin=0.4em,
  xrightmargin=0.4em,
  aboveskip=0.6em,
  belowskip=0.6em
}

\title{\textbf{A Lean Verified Derivation of Klein--Gordon and Schr\"odinger Limits from a Two Field C19 Lattice Action}}
\author{Greg D. Partin\\
\small LFM Research, Los Angeles, California, USA\\
\small ORCID: \href{https://orcid.org/0009-0004-0327-6528}{0009-0004-0327-6528}}
\date{January 4, 2027\\[0.35em]
\small Revised research preprint, edition 2.3\\
\small Owner commit \texttt{0cc265760029c94e1af1b1c34e59a6cda7228b30}}

\begin{document}
\maketitle

\begin{abstract}
We retain the fourteen-stage machine-checked derivation of scoped Klein--Gordon and nonrelativistic Schr\"odinger continuum readouts from the Paper 45 v40.5 two-field C19 lattice action. The formal chain starts from one reciprocal action for native complex three-component fields $\Psi_i$ and $\chi_i$, with unit kinetic weights, a sixth-power $\chi$-density well, a directed exterior-area coupling, and a full-vector C19 $\chi$ spring. Lean computes the selected transverse tangent about the stationary uniform vacuum, derives its exact finite-lattice centered-time dispersion, proves the weighted C19 coefficient $12$, and controls the spatial and temporal defects. An explicitly normalized long-wavelength phase readout yields
\[
  (\partial_t^2-12\nabla^2+361)\phi=0.
\]
Selecting its positive-frequency branch, removing the rest phase, and applying a stated parabolic scaling yields
\[
  \ii\partial_Tu=-\frac{6}{19}\nabla_X^2u,
\]
with an exact symbol decomposition and a proved remainder bound. Beyond finite mode sums, Lean proves arbitrary-state stability, Taylor-derived C19 consistency, and sitewise finite-time convergence in position and staggered velocity for constructed native evolutions near smooth, non-plane-wave Klein--Gordon reference families. The error is bounded by
\[
  e^{458T}\left[E_0+T\left(\frac{M_t\dt^2}{12}+2M_s\right)\right].
\]
The revised edition adds spatial reconstruction and integrated convergence bounds, an alternating-data obstruction, a finite-horizon nonlinear shadow theorem for small real orthogonal launches, and local temporal/spatial calibration. For a supplied harmonic rotating profile obeying recovery and amplitude bounds, the exact nonlinear update gives exponential matter-tail decay and a summable squared-amplitude truncation estimate. These conditional results do not establish the existence or stability of a nonlinear localized core, convergence of arbitrary nonlinear trajectories, a physical particle, quantization, SI calibration, or empirical validity.
 Edition 2.1 further establishes a free positive-frequency continuum comparison on the actual Lebesgue $L^2(\R^3;\C)$ space: the maximal positive self-adjoint Fourier Hamiltonian, full distributional Klein--Gordon equation for arbitrary $L^2$ initial data, the prepared Schwartz Cauchy comparison, the explicit spectral-window remainder, and uniform strong Schr\"odinger convergence on bounded time intervals for each fixed datum. It identifies the earlier native continuum envelope by exact rescaling, but does not claim general lattice $L^2$ convergence, operator-norm convergence, or an empirical result.
\end{abstract}

\noindent\textbf{Reproducibility.}
The formal source is available in the \href{https://github.com/gpartin/LeanKleinGordonDerivation}{public GitHub repository}. The spectral certificate is \path{v405_yields_klein_gordon_and_schrodinger}; the general evolution theorems include \path{smooth_standard_KG_general_convergence} and \path{smooth_standard_KG_family_converges}. The original certified chain and distinct accepted localization extension are documented in Section~\ref{sec:extension}. The new direct-main proof receipt and exact source for the continuum $L^2$ extension are given in Section~\ref{sec:l2-nr-extension}.

\noindent\textbf{Edition and license.} This revised edition supersedes no prior rights. The first edition remains accessible at \href{https://doi.org/10.5281/zenodo.25028151}{10.5281/zenodo.25028151}. Edition 2.0 remains unchanged at \href{https://doi.org/10.5281/zenodo.25644362}{10.5281/zenodo.25644362}; the concept record remains \href{https://doi.org/10.5281/zenodo.25028150}{10.5281/zenodo.25028150}. The manuscript is licensed \href{https://creativecommons.org/licenses/by-nc-nd/4.0/}{CC BY-NC-ND 4.0}; Lean source licenses are separate.

\tableofcontents
\newpage

\section{Introduction}

Klein--Gordon and Schr\"odinger equations are usually introduced as continuum laws. A separate mathematical question is whether they can be obtained as controlled readouts of a specified discrete action rather than inserted as target evolution equations. This paper answers that question for one selected linearized branch of the Paper 45 v40.5 C19 lattice action.

At every cubic-lattice site the native model stores two fields,
\begin{equation}
  \PsiF_i,\chiF_i\in\C^3.
\end{equation}
The formal route is
\begin{equation}
\begin{aligned}
\text{v40.5 action}
&\longrightarrow \text{stationary uniform vacuum}
\longrightarrow \text{selected transverse tangent}\\
&\longrightarrow \text{exact C19 centered dispersion}
\longrightarrow \text{normalized Klein--Gordon readout}\\
&\longrightarrow \text{positive-frequency rest envelope}
\longrightarrow \text{free Schr\"odinger readout},
\end{aligned}
\label{eq:proof-route}
\end{equation}
followed by an independent time-domain stability and consistency chain that extends the Klein--Gordon result beyond finite Fourier sums.

The distinction between the discrete phase and the normalized continuum readout is essential. For native wave number $hk$, the unscaled lattice squared frequency tends to the rest gap $361$ as $h\to0$. The Klein--Gordon spatial term appears after subtracting that rest contribution, dividing the long-wave shift by $h^2$, and restoring the rest contribution. Likewise, the Schr\"odinger variables are the slow coordinates $X=h x_{\mathrm{native}}$ and $T=h^2t_{\mathrm{native}}$. These transformations are part of the proved statements, not optional interpretations.

\subsection{Contributions}

The verified chain establishes the following.
\begin{enumerate}
  \item The root formalization records the Paper 45 v40.5 action, its directed C19 local incident-star variation, unit inertial pairing, and a stationary uniform vacuum.
  \item The selected transverse scalar tangent and its first-order decoupling from $\chi$ are derived from that variation.
  \item The exact finite-lattice, finite-timestep dispersion relation is proved for both frequency signs.
  \item The weighted C19 second moment gives the isotropic coefficient $12$, with explicit spatial and centered-time error bounds.
  \item Finite sums of the normalized limiting modes are proved to satisfy the three-dimensional Klein--Gordon equation.
  \item The positive-frequency rest-envelope symbol is decomposed exactly into its Schr\"odinger term and a bounded remainder; the coefficient $6/19$ is derived as $12/(2\cdot19)$.
  \item Finite complex mode sums are proved to satisfy the free Schr\"odinger equation and to arise as pointwise limits of the scaled rest envelopes.
  \item A separate non-modal proof establishes arbitrary-state stability, Taylor consistency, C19 isotropy from joint spatial $C^2$ regularity, and finite-time convergence for smooth non-plane-wave reference families.
  \item Fourteen stage audits and a publication audit reject unfinished proofs and dependencies on nonstandard axioms.
\end{enumerate}

\section{Native v40.5 lattice framework}

\subsection{Fields, geometry, and constants}

Let $i\in\Z^3$ label a lattice site. Define
\begin{equation}
  \rho_{\Psi,i}=\PsiF_i^\dagger\PsiF_i,
  \qquad
  \rho_{\chi,i}=\chiF_i^\dagger\chiF_i,
  \qquad
  W_i=\chiF_i\times\PsiF_i.
\label{eq:composites}
\end{equation}
The C19 neighborhood has six face offsets of relative weight $2$ and twelve edge offsets of relative weight $1$. Both orientations occur in the directed bond list. The native constants used by this derivation are
\begin{equation}
  \chi_0=19,
  \qquad
  \kappa=19,
  \qquad
  B=\frac{\chi_0}{\kappa}=1.
\label{eq:constants}
\end{equation}
These are inputs of the named v40.5 framework. The present repository does not independently derive $\chi_0=19$ from nature.

\subsection{Reciprocal action}

The action is
\begin{equation}
  L=T-U,
\end{equation}
with
\begin{equation}
  T=\frac12\sum_i\norm{\dot\PsiF_i}^2
  +\frac12\sum_i\norm{\dot\chiF_i}^2,
\label{eq:kinetic}
\end{equation}
and
\begin{equation}
  U=U_{\mathrm{local}}+U_{\mathrm{area}}+U_{\mathrm{spring}},
\end{equation}
where
\begin{equation}
  U_{\mathrm{local}}=
  \sum_i\left[
  \frac{(\rho_{\chi,i}-\chi_0^2)^6}{4\chi_0^8}
  +\frac12\rho_{\chi,i}\rho_{\Psi,i}
  +\frac14\rho_{\Psi,i}^2
  \right],
\label{eq:ulocal}
\end{equation}
\begin{equation}
  U_{\mathrm{area}}=
  \sum_i\sum_{n\in C19}
  \frac{w_n}{2\chi_0^2}\norm{W_{i+n}-W_i}^2,
\label{eq:uarea}
\end{equation}
and
\begin{equation}
  U_{\mathrm{spring}}=
  \sum_i\sum_{n\in C19}
  \frac{w_n}{2}\norm{\chiF_{i+n}-\chiF_i}^2.
\label{eq:uspring}
\end{equation}
All native accelerations are reciprocal variations of this one action. The compact equation families are
\begin{equation}
  \ddot\PsiF_i=-\frac{\delta U}{\delta\PsiF_i^\dagger},
  \qquad
  \ddot\chiF_i=-\frac{\delta U}{\delta\chiF_i^\dagger}.
\label{eq:native-variation}
\end{equation}
Lean implements and differentiates the real and imaginary coordinates of the local incident star, including every outgoing and incoming directed area and spring bond. It does not assume a complex derivative convention as an extra premise.

The synchronous centered update is
\begin{equation}
  q_i^{m+1}=2q_i^m-q_i^{m-1}+\dt^2a_i(q^m),
  \qquad q=(\PsiF,\chiF),
\label{eq:centered}
\end{equation}
with all accelerations evaluated from the same committed layer before either next layer is committed.

\subsection{Stationary background and exact scope}

The selected background is
\begin{equation}
  \PsiF_i=0,
  \qquad
  \chiF_i=(\chi_0,0,0)=(19,0,0).
\label{eq:vacuum}
\end{equation}
The formalization proves that Eq.~\eqref{eq:vacuum} remains fixed under the complete centered update. The sixth-power density well and direct $\chi$ spring remain present in the root action; their first-order contribution vanishes on the pure transverse $\Psi$ branch used below.

The repository formalizes the translation-invariant local incident star on $\Z^3$. It does not repeat the separate finite-periodic global-sum equivalence theorem maintained by the framework authority.

\section{Action-derived transverse tangent}

Take one complex component of $\PsiF$ orthogonal to the background direction in Eq.~\eqref{eq:vacuum}, and denote either real scalar component by $u_i$. Lean derives the first-order acceleration
\begin{equation}
  a_i=-\chi_0^2u_i
  +2\sum_{n\in C19}w_n(u_{i+n}-u_i).
\label{eq:scalar-force}
\end{equation}
With $\chi_0=19$,
\begin{equation}
  a_i=-361u_i
  +2\sum_{n\in C19}w_n(u_{i+n}-u_i).
\end{equation}
The rest gap comes from the mixed local energy $\rho_\chi\rho_\Psi/2$. The factor $2$ in the spatial term is the combined incoming and outgoing directed-bond contribution. On this branch the first-order $\chi$ acceleration is zero, and the direct $\chi$ spring contributes no mixed $\Psi$ coefficient. These vanishings are proved specializations of the root variation rather than deleted action terms.

Substitution into Eq.~\eqref{eq:centered} gives
\begin{equation}
  u_i^{m+1}-2u_i^m+u_i^{m-1}
  =\dt^2\left[-361u_i^m
  +2\sum_{n\in C19}w_n(u_{i+n}^m-u_i^m)\right].
\label{eq:scalar-recurrence}
\end{equation}

\section{Exact lattice dispersion}

Choose one displacement $b$ from each of the nine opposite C19 pairs and define
\begin{equation}
  \mathcal S(k)=4\sum_{b\in C19_+}w_b\,[1-\cos(k\cdot b)].
\label{eq:spatial-symbol}
\end{equation}
For a real mode
\begin{equation}
  u_i^m=\cos(\theta+k\cdot i-m\dt\,\omega),
\end{equation}
Lean proves that Eq.~\eqref{eq:scalar-recurrence} holds if and only if
\begin{equation}
  2[1-\cos(\omega\dt)]
  =\dt^2[361+\mathcal S(k)].
\label{eq:exact-dispersion}
\end{equation}
For $E^2=361+\mathcal S(k)$, $\dt>0$, and $\dt\sqrt{E^2}\le2$, both principal signed solutions are
\begin{equation}
  \omega_\pm=\pm\frac{2}{\dt}
  \arcsin\!\left(\frac{\dt\sqrt{E^2}}{2}\right).
\label{eq:resolved-frequency}
\end{equation}
Thus the centered-time dispersion and its stability range are exact finite-lattice statements before any continuum limit is taken.

\section{Normalized Klein--Gordon limit}

\subsection{C19 second moment and errors}

Fix a continuum wave vector $k$ and sample the same recurrence at lattice wave vector $hk$. The weighted C19 second moment is isotropic and gives
\begin{equation}
  \mathcal S(hk)=12h^2\abs{k}^2+\order{h^4}.
\label{eq:c19-second-moment}
\end{equation}
More precisely, with
\begin{equation}
  C(k)=\sum_{b\in C19_+}\frac{w_b}{6}(k\cdot b)^4,
\end{equation}
the spatial defect is bounded by $h^4C(k)$. The centered-time defect satisfies
\begin{equation}
  \abs{\omega^2-\frac{2[1-\cos(\omega\dt)]}{\dt^2}}
  \le\frac{\dt^2\omega^4}{12}.
\label{eq:time-defect}
\end{equation}
Combining the two controls yields the documented native-mode estimate
\begin{equation}
  \abs{\omega^2-(361+12h^2\abs{k}^2)}
  \le\frac{\dt^2\omega^4}{12}+h^4C(k).
\label{eq:combined-spectral-error}
\end{equation}

\subsection{The required normalization}

Let
\begin{equation}
  D(h)=\frac{2[1-\cos(\omega\dt)]}{\dt^2}.
\end{equation}
On the exact native mode, $D(h)=361+\mathcal S(hk)$ and hence $D(h)\to361$. The proved continuum phase readout is instead
\begin{equation}
  \Omega(h)^2=361+\frac{D(h)-361}{h^2}.
\label{eq:normalized-readout}
\end{equation}
Lean proves
\begin{equation}
  \Omega(h)^2\longrightarrow361+12\abs{k}^2,
  \qquad h\to0,
\label{eq:kg-dispersion}
\end{equation}
with normalized spatial error bounded by $h^2C(k)$. This is not a claim that the unscaled native phase frequency has the limit on the right side of Eq.~\eqref{eq:kg-dispersion}.

\subsection{Operator identity}

For finite sums of modes reconstructed with the limiting frequency in Eq.~\eqref{eq:kg-dispersion}, Lean differentiates the resulting functions and proves
\begin{equation}
  (\partial_t^2-12\nabla^2+361)\phi=0,
\label{eq:kg}
\end{equation}
where
\begin{equation}
  \nabla^2=\partial_x^2+\partial_y^2+\partial_z^2.
\end{equation}
The equation applies separately to the real and imaginary parts of the selected complex scalar amplitude. The coefficient $361=19^2$ is the squared tangent rest gap, while $12$ is the derived weighted C19 second moment. Neither is inserted as an independent Klein--Gordon parameter.

\subsection{Formal mass-zero control}

Setting the continuum mass coefficient in Eq.~\eqref{eq:kg} to zero gives the formal operator
\begin{equation}
  \partial_t^2\phi-12\nabla^2\phi=0.
\label{eq:formal-massless}
\end{equation}
Lean checks this mathematical specialization. It separately checks the native tangent at $\chi=0$, where both the local gap and the spatial coefficient vanish, leaving
\begin{equation}
  u_i^{m+1}=2u_i^m-u_i^{m-1}.
\end{equation}
Therefore Eq.~\eqref{eq:formal-massless} is not evidence for a propagating native massless sector on this selected zero-$\chi$ branch. The control is not used in the Schr\"odinger derivation.

\section{Positive-frequency Schr\"odinger limit}

\subsection{Exact rest-envelope decomposition}

Select the positive-frequency branch of Eq.~\eqref{eq:kg-dispersion}. For
\begin{equation}
  q=12\abs{k}^2\ge0,
\end{equation}
Lean proves the exact identity
\begin{equation}
\begin{aligned}
\sqrt{19^2+q}-19
={}&\frac{q}{2\cdot19}\\
&-\frac{q^2}
{2\cdot19\,[\sqrt{19^2+q}+19]^2}.
\end{aligned}
\label{eq:rest-envelope-split}
\end{equation}
The magnitude of the second term is bounded by
\begin{equation}
  \abs{R(q)}\le\frac{q^2}{8\cdot19^3}.
\label{eq:sch-remainder}
\end{equation}
No independent nonrelativistic mass shell is assumed.

\subsection{Parabolic slow coordinates}

Replace $k$ by $hk$ and divide the rest-envelope frequency by $h^2$. Equivalently, introduce the slow coordinates
\begin{equation}
  X=h x_{\mathrm{native}},
  \qquad
  T=h^2t_{\mathrm{native}}.
\label{eq:slow-coordinates}
\end{equation}
The scaled remainder in Eq.~\eqref{eq:rest-envelope-split} tends to zero, and the limiting envelope symbol is
\begin{equation}
  \frac{12\abs{k}^2}{2\cdot19}
  =\frac{6}{19}\abs{k}^2.
\label{eq:sch-symbol}
\end{equation}
For finite complex mode sums, Lean proves pointwise convergence to $u(T,X)$ and the differential identity
\begin{equation}
  \ii\partial_Tu+\frac6{19}\nabla_X^2u=0,
\end{equation}
or equivalently
\begin{equation}
  \ii\partial_Tu=-\frac6{19}\nabla_X^2u.
\label{eq:schrodinger}
\end{equation}
The coefficient $6/19$ is therefore derived as the C19 coefficient divided by twice the rest frequency. Equation~\eqref{eq:schrodinger} is a finite-mode, positive-frequency, low-momentum rest-envelope theorem, not a theorem about arbitrary nonlinear native data.

\section{General smooth-reference evolution theorem}

Stages 11--14 leave the plane-wave sector and study arbitrary real configurations of the exact linear scalar recurrence Eq.~\eqref{eq:scalar-recurrence}.

\subsection{Arbitrary-state stability}

The total directed C19 relative weight is
\begin{equation}
  6(2)+12(1)=24.
\end{equation}
Lean proves that the scalar force is uniformly Lipschitz with constant
\begin{equation}
  19^2+4(24)=457.
\label{eq:lipschitz}
\end{equation}
The centered recurrence is rewritten losslessly as a position and backward-interval velocity step. Iterating the one-step estimate gives, for initial phase error $E_0$, uniform residual $R$, and $n\dt\le T$,
\begin{equation}
  E_n\le e^{458T}(E_0+TR).
\label{eq:abstract-stability}
\end{equation}
This result contains no Fourier or Klein--Gordon premise. A reference sequence enters only through its explicitly defined recurrence residual.

\subsection{Taylor consistency}

For a four-times continuously differentiable one-dimensional trace, Lean derives from Mathlib's Taylor theorem
\begin{equation}
  \abs{
  f(t+h)-2f(t)+f(t-h)-h^2f''(t)}
  \le\frac{M h^4}{12},
\label{eq:taylor-centered}
\end{equation}
when the fourth derivative is bounded by $M$ on the relevant interval. Applied in time, this produces the residual term $M_t\dt^2/12$ after division by $\dt^2$.

For the nine undirected C19 bond directions, Lean proves that the weighted Hessian contractions cancel all mixed entries and give exactly $12$ times the Cartesian trace. Joint spatial $C^2$ regularity supplies each bond directional second derivative through the chain rule and Hessian symmetry. Thus C19 isotropy is derived from ordinary smoothness rather than inserted as an independent compatibility axiom.

If $M_s$ bounds the relevant fourth directional derivatives along the positive C19 bonds, the spatial-force defect is bounded by $2M_s$. The total consistency residual is therefore
\begin{equation}
  R\le\frac{M_t\dt^2}{12}+2M_s.
\label{eq:consistency-residual}
\end{equation}

\subsection{Finite-time convergence}

Substitution of Eq.~\eqref{eq:consistency-residual} into Eq.~\eqref{eq:abstract-stability} gives
\begin{equation}
  E_n\le e^{458T}
  \left[E_0+T\left(\frac{M_t\dt^2}{12}+2M_s\right)\right].
\label{eq:finite-time-bound}
\end{equation}
Stage 14 constructs the native phase evolution by iterating the exact phase step and proves sitewise convergence in both position and staggered velocity on each fixed finite time horizon when
\begin{equation}
  \dt\to0,
  \qquad E_0\to0,
  \qquad M_s\to0.
\end{equation}
This theorem has no plane-wave hypothesis. Its initial phases must be uniformly close to sampled smooth standard Klein--Gordon reference trajectories, and the family must have vanishing long-wave directional defect. It is not a theorem for every bounded lattice datum, a nonlinear v40.5 trajectory, or a fixed-physical-scale interpolation as lattice spacing tends to zero.

\section{Extensions since the first edition}\label{sec:extension}
The first edition (December 9, 2026, DOI \href{https://doi.org/10.5281/zenodo.25028151}{10.5281/zenodo.25028151}) ended at Stage 14. The scalar continuum result above is unchanged. The following independently verified extensions materially change what may be claimed for the specified action. They do not alter its force coefficients or establish unrestricted nonlinear continuum convergence.

\subsection{Spatial reconstruction and data perturbations}
Stage 15 reconstructs position and staggered velocity by evaluating the lower lattice corner of the cell containing a physical observation point, including negative coordinates. For sampling width $\ell>0$ and spatial Lipschitz cap $L$, the uniform reconstruction error for either component is bounded by the Stage 14 error plus $3L\ell$. Reference values must agree at every sampled lattice point; the velocity reference remains the staggered one. The bound applies uniformly in location and at layers within the finite horizon, including moving observation points. It does not make the native rest gap a fixed physical mass.

Stage 16 allows an additional initial uniform perturbation $E$ in both phase components. The additional phase error is bounded by $e^{458T}E$. A single-site spike can have a discrepancy of one on nested grids even at the initial layer; mere boundedness cannot guarantee uniform convergence.

Stage 22 instead measures the weighted absolute difference on a finite set $S$, using $\ell^3\sum_{i\in S}|e_i|$ for each of position and staggered velocity. An initial bound $A$ on every finite set leads to an error at most $e^{458T}A$ for $0\leq\dt\leq1$. If a reference family has uniform error $B$ on a region of volume at most $V$, its combined error is at most
\[
 VB+e^{458T}A.
\]
A single-site spike costs only $\ell^3$ in this norm. Conversely, alternating planes, with data one for odd first coordinate and zero for even first coordinate, obstruct convergence to any one sampled reference on the fixed physical box $[0,2)\times[0,1)\times[0,1)$. The coarse absolute error plus eight times the fine absolute error on spacings $1/n$ and $1/(2n)$ is at least one. This is a precise initial-layer obstruction to arbitrary bounded-data convergence; no conclusion about weak averaging follows. See \path{KleinGordonFormal.Integrated.box_obstruction} in the reviewed project.

\subsection{Other tangent and finite-amplitude shadow}
The Stage 17 spring calculation treats a transverse perturbation of $\chi$ at $\Psi=0$, at substrate radius $r$. Its squared linear frequency is $K_{19}(k)+3(r^2-361)^5/19^8$. At the radius-19 vacuum the local term is zero. At the zero state the local term is $-1083$, and $K_{19}\leq96$; no real phase satisfies the corresponding oscillatory centered law for nonzero time step. On an axis the vacuum symbol is $24(1-\cos k)$. This is a scalar tangent calculation, not a derivation of electromagnetic observables or arbitrary nonlinear light superposition.

For the real orthogonal sector set the second real matter component to $p$ and the first real substrate component to $r$ at each site. Both evolve freely. Let
\[
 F(q)_i=-361q_i+2\sum_{n\in N}w_n(q_{i+n}-q_i).
\]
The native acceleration for matter is
\[
 r_i F(rp)_i/361-p_i^3.
\]
The reciprocal bond term acts on the product $rp$ and cannot be replaced by a frozen substrate. Stage 18 compares coupled histories with the scalar reference update $F(p)$. If every middle layer satisfies $|p|\leq P$, $|r-19|\leq D$, the initial phase error is at most $E$, and $0<\dt\leq1$ over $N\dt\leq T$, the error in position and backward velocity is bounded by
\[
 e^{458T}(E+TR),\qquad
 R=\frac{457PD(38+D)}{361}+P^3.
\]
The intermediate amplitude bounds are hypotheses here, not a prediction of lifespan.

Stage 20 proves such control from the two initial layers for a specified family. Use time step $h$ with $0<h\leq1/19$. At the second layer let $|p|$ and its backward velocity divided by 24 be at most $a$, and let $|r-19|$ and its backward velocity divided by 24 be at most $a^2$. The scalar recurrence starts at the identical two matter layers. For $A=a e^{72T}\leq1$, the theorem \path{KleinGordonFormal.Shadow.launch_shadow} gives both position and backward velocity error at most
\[
 24A^3
\]
at every step $nh\leq T$ in the freely evolving real orthogonal solution. Thus for fixed finite $T$ and positive tolerance $\epsilon$, small enough $a$ ensures $24(a e^{72T})^3\leq\epsilon$. The constants 24 and 72 are error-estimate constants, not changes to the action. No arbitrary complex-data or infinite-horizon stability assertion is made.

\subsection{Local wave calibration}
Stage 19 compares a cosine crest and a flat reference at equal nonzero matter amplitude $b$, with perpendicular radius-19 substrate on the middle layer. The ratio of the centered-curvature readings is exactly
\[
 1+\frac{K_{19}(k)}{361+b^2}.
\]
The common nonzero time step cancels. Stage 21 uses two separated initial preparations and finite windows, one a cosine mode patch and the other a constant reference patch. At each station four consecutive signed samples $y_0,\ldots,y_3$ define the dimensionless reading
\[
 \frac{(2y_1-y_0-y_2)y_1+(2y_2-y_1-y_3)y_2}{y_1^2+y_2^2}.
\]
For any fixed finite horizon and positive tolerance, small enough positive initial amplitude makes both denominators and the reference reading positive at all the prescribed windows. The probe/reference ratio approaches the squared native mode energy divided by 361, without independently retuning each window. The verified LeanPool theorem \path{KleinGordonFormal.Calibration.agreement} compares the temporal reading and spatial bond-correlation estimate in this weak-amplitude limit. The preparations require the stated patch sizes and synchronized windows. This does not derive an autonomous ruler or clock synchronization through signals, a unique wave vector, or SI units.

\subsection{Linear and nonlinear exterior decay}
The localization extension imports, rather than reimplements, Michel Hua's Lean formalization of the discrete Combes--Thomas estimate \cite{combes1973}. At time step $1/19$, the linear transverse harmonic recurrence on a finite exterior patch has conductances twice the native weights (4 at faces, 2 at edges), interior row sum at most 48, and detuning positive when the harmonic gain exceeds $1/2$. For a nonempty finite source cover $S$ containing every site with nonzero boundary forcing, the theorem \path{KleinGordonFormal.Localization.native_exterior_decay_in_cells} gives exponential decay in Chebyshev distance to $S$, with admissible exponent $\operatorname{arcosh}(1+\mathrm{detuning}/96)$. The exterior profile is supplied; the result does not construct a self-sustaining core.

The nonlinear extension is a different argument. Matter lies in a fixed complex polarization plane and shares one harmonic phase across sites, while the static substrate is on the perpendicular real axis. The amplitude equations imply the full centered update on the three consecutive layers; the variation tests arbitrary components, not just a preselected scalar direction. Suppose the time step is $1/19$, the phase advance is $\Omega$, and the native amplitude profile has nonnegative $p$, substrate amplitude $r\geq9$, and $rp\leq M$ globally. Assume
\[
 722(1-\cos\Omega)\leq317,\qquad r^2\geq336
\]
outside a nonempty finite core $S$ (the phase restriction holds globally). The exact nonlinear update yields
\[
 p_i\leq (M/9)(12/17)^n
 \quad\text{whenever}\quad \operatorname{dist}_\infty(i,S)\geq n.
\]
This direct weighted-neighbor contraction does not apply Hua's resolvent result to the nonlinear system.

The integrated theorem in accepted LeanPool PR 1447 further proves $p$ and $p^2$ summable on the infinite lattice for the same supplied profile. For the finite window of points within $n$ Chebyshev steps of $S$ the omitted squared amplitude obeys
\[
 0\leq\sum_{\operatorname{dist}_\infty(i,S)>n}p_i^2
 \leq6859\,|S|(M/9)^2(12/17)^{n+1}.
\]
The finite-window squared norm therefore converges to the full norm. It bounds truncation of a given profile, not the boundary effects of a separate finite-domain simulation. Neither existence nor stability of a nonlinear core, its identification as a physical particle, nor localization of the substrate or a Dirac spinor has been proved by this tail theorem. These are explicit open problems.

\subsection{Reviewed source, audit and changelog}
The unchanged Stage 1--14 chain corresponds to the original source pin \href{https://github.com/gpartin/LeanKleinGordonDerivation/tree/40d5a30ae9b36758a24c95083e76e29817f35fd3}{40d5a30ae9b3} and merged \href{https://github.com/LeanPool/lean-pool/pull/1264}{PR 1264}. This revision cites the verified \href{https://github.com/LeanPool/lean-pool/blob/main/LeanPool/projects/klein-gordon-derivation.yaml}{Klein--Gordon project card}, whose standalone source is \href{https://github.com/gpartin/LeanKleinGordonDerivation/tree/9b1b2a559751765e9b89bbc8450436ecde3aa734}{9b1b2a559751}, and the public owner revision \href{https://github.com/gpartin/LeanKleinGordonDerivation/tree/657986684051b36c55a484bf159f876ddc015287}{657986684051}. Accepted \href{https://github.com/LeanPool/lean-pool/pull/1443}{PR 1443} and \href{https://github.com/LeanPool/lean-pool/pull/1447}{PR 1447} are the relevant extensions. The latter explicitly credits Michel Hua's graph estimate (\href{https://github.com/LeanPool/lean-pool/blob/bb5157f0f70bf326aa913a00310efc2ad77979ad/LeanPool/DiscreteCombesThomas.lean}{upstream proof}). The original paper is retained as a separately DOI-addressable edition.

\begin{itemize}
\item Edition 2.0 retains the original two continuum operators and Stage 14 bound; these are not claimed as new.
\item Adds the spatial reconstruction, initial-data stability and integrated convergence/obstruction.
\item Adds the substrate tangent, finite-amplitude real-sector shadow estimate and local calibration.
\item Adds the linear exterior bound with explicit upstream attribution, exact nonlinear rotating update, conditional nonlinear tail and integrated truncation theorem.
\item Updates source pins and claim boundaries. No physical calibration, core-existence or general nonlinear convergence claim is added.
\end{itemize}

\section{Formal verification architecture}

The public entry point re-exports both the Stage 10 spectral certificate and the Stage 14 evolution result:
\begin{lstlisting}[style=leanstyle]
public import KleinGordonFormal.Core.KleinGordon010Certificate
public import KleinGordonFormal.Core.KleinGordon014EvolutionConvergence
\end{lstlisting}
The original fourteen-stage publication audit checks the principal declarations, including
\begin{lstlisting}[style=leanstyle]
#print axioms v405_yields_klein_gordon_and_schrodinger
#print axioms finite_schrodinger_waves_solve_native_equation
#print axioms c19_isotropicWave_of_contDiff
#print axioms smooth_standard_KG_general_convergence
#print axioms smooth_standard_KG_family_converges
\end{lstlisting}

\begin{longtable}{>{\raggedright\arraybackslash}p{0.13\textwidth} >{\raggedright\arraybackslash}p{0.69\textwidth} >{\centering\arraybackslash}p{0.09\textwidth}}
\caption{Machine-checked proof stages.}\label{tab:gates}\\
\toprule
Stage & Principal result & Status\\
\midrule
\endfirsthead
\toprule
Stage & Principal result & Status\\
\midrule
\endhead
001 & Exact v40.5 action, C19 geometry, real-coordinate incident-star variation, unit inertia, and stationary vacuum & PASS\\
002 & Action-derived selected transverse scalar tangent and centered update & PASS\\
003 & Exact finite-lattice, finite-timestep dispersion with both signed frequencies & PASS\\
004 & C19 coefficient $12$, normalized long-wave readout, and spatial/time error bounds & PASS\\
005 & Three-dimensional Klein--Gordon operator for finite limiting mode sums & PASS\\
006 & Formal mass-zero operator control and distinct zero-$\chi$ native response & PASS\\
007 & Cumulative v40.5 Klein--Gordon certificate & PASS\\
008 & Positive-frequency rest-envelope split, remainder bound, and scaled symbol limit & PASS\\
009 & Free Schr\"odinger operator and finite-sum convergence & PASS\\
010 & Joint v40.5 Klein--Gordon/Schr\"odinger certificate & PASS\\
011 & Arbitrary-state force stability and one-step phase bound & PASS\\
012 & Iterated finite-time residual estimate & PASS\\
013 & Taylor consistency, $C^2$ Hessian bridge, C19 isotropy, and combined bound & PASS\\
014 & Constructed native evolution and general smooth-reference convergence & PASS\\
\bottomrule
\end{longtable}

The release verifier scans the formal sources for \texttt{sorry}, \texttt{admit}, and custom axiom or constant declarations, builds the complete current library, runs the stage audits and the publication audit, and checks every reported kernel dependency against the allowlist
\begin{equation}
  \texttt{propext},
  \qquad
  \texttt{Classical.choice},
  \qquad
  \texttt{Quot.sound}.
\end{equation}
The expected final marker is
\begin{lstlisting}[style=leanstyle]
V405_KG_SCHRODINGER_GENERAL_EVOLUTION_VERIFICATION_PASS
\end{lstlisting}

\section{Review and provenance}

G. D. Partin directed the mathematical investigation and reviewed the results. AI agents assisted with Lean implementation, refactoring, documentation, verification, and preparation of this manuscript revision. The LeanPool card provides provenance and reviewer-credit details.

The original fourteen-stage package responds to the formal-review concern that a finite-mode spectral identity alone does not establish approximation of general lattice evolution. Stages 11--14 add the scoped stability-consistency-convergence theorem rather than broadening the spectral theorem by assertion.

LeanPool review of PR 1264 produced two source-level changes that were present in the first edition standalone commit: C19 bond-Hessian compatibility is derived from joint spatial $C^2$ regularity, and the headline assumptions and exposition were tightened. The reviewed pull request was merged on December 9, 2026. Archive acceptance is evidence about formal-source review and reproducibility, not validation of the physical framework.

The weighted C19 second-moment geometry overlaps earlier maintained C19 formalizations. This work claims the compiled action-to-limit dependency chain and its error controls, not discovery of the general fact that symmetric lattice stencils can approximate isotropic differential operators.

\section{Relation to established continuum and numerical results}

The Klein--Gordon equation arose historically as a relativistic scalar wave equation \cite{klein1926,gordon1926}. The nonrelativistic positive-frequency reduction to Schr\"odinger evolution is standard in continuum analysis \cite{schrodinger1926}. Stability plus consistency as the architecture of convergence for linear finite-difference schemes is likewise classical \cite{laxrichtmyer1956,strikwerda2004}.

The contribution here is not the discovery of these continuum equations. It is the machine-checked specialization of those ideas to one declared two-field C19 action, including:
\begin{itemize}
  \item the root action and real-coordinate incident-star variation;
  \item the selected tangent and exact centered dispersion;
  \item the nontrivial normalized phase readout;
  \item explicit spatial, temporal, rest-envelope, and finite-time errors;
  \item a formal $C^2$-to-C19-isotropy bridge; and
  \item a compiled audit from the v40.5 root to both continuum operators and the general smooth-reference theorem.
\end{itemize}

\section{Positive-frequency continuum evolution in the Lebesgue \texorpdfstring{$L^2$}{L2} space}
\label{sec:l2-nr-extension}

Edition 2.1 adds a general continuum comparison in the actual Hilbert space
$\mathcal H=L^2(\R^3;\C)$, without replacing the preceding finite-mode,
smooth-reference, or lattice estimates. The positive-frequency continuum
construction and comparison use the existing, independently implemented
Tau Ceti Fourier, phase-group, Stone-generator, Schr\"odinger, and distribution
interfaces \cite{tauceti}. The new owner formalization is the mathematical
contribution of this edition. The general statement is distinct from a
claim that arbitrary nonlinear lattice data converge in the $L^2$ norm.

\subsection{Positive relativistic and nonrelativistic Hamiltonians}

Let $m,c,\hbar>0$. With the Fourier convention used in the imported library,
$\xi\in\R^3$ has linear momentum $p=2\pi\hbar\xi$ and radial magnitude
$r=\norm{p}$. The positive relativistic and quadratic energies are
\begin{align}
 E_c(r)&=\sqrt{m^2c^4+c^2r^2}, & E_{\rm NR}(r)&=\frac{r^2}{2m},\
 \widetilde E_c(r)&=E_c(r)-mc^2.
\end{align}
The actual Fourier phase groups give the self-adjoint operators $H_c$ and
$H_{\rm NR}$ as their Stone generators. The formal characterization is the
maximal square-moment domain, not a domain restricted to a finite collection
of modes:
\begin{align}
 \operatorname{dom}H_c&=\{f\in\mathcal H:E_c(\norm{2\pi\hbar\xi})\widehat f(\xi)
                        \in L^2\},\\
 \widehat{H_cf}(\xi)&=E_c(\norm{2\pi\hbar\xi})\widehat f(\xi)
 \quad\text{a.e.},\\
 \operatorname{Re}\langle f,H_cf\rangle&\ge0\quad (f\in\operatorname{dom}H_c).
\end{align}
The nonrelativistic operator has the analogous domain and Fourier
representation. The positive-frequency unitary orbit
\begin{equation}
 \phi_c(t)=\exp(-\ii tH_c/\hbar)f
\end{equation}
is constructed through the imported phase group, with $\phi_c(0)=f$.
The strong Hilbert-space derivative at zero equals
$-\ii H_cf/\hbar$ on $\operatorname{dom}H_c$. Conversely, when $\hbar>0$,
existence of that derivative implies membership in the same maximal domain.
The result does not assume differentiability of arbitrary $f\in\mathcal H$.

\subsection{Full distribution equation and homogeneous Cauchy data}

For arbitrary $f\in\mathcal H$, the weak equation follows by transferring
time derivatives to Schwartz spatial test functions. Pairing against compactly
supported smooth temporal and spatial tests gives a separately continuous
real-bilinear pairing. The independent Schwartz kernel theorem produces an
actual spacetime distribution and tensor-product density upgrades the
identity from separable tests to all spacetime test functions. Thus, in the
sense of distributions,
\begin{equation}
 (\hbar^2\partial_t^2-\hbar^2c^2\Delta+m^2c^4)\phi_c=0.
\end{equation}
No $L^2$ time derivative is imposed on the initial datum for this statement.

For Schwartz data $f,g$, write $\omega(\xi)=E_c(\norm{2\pi\hbar\xi})/\hbar$.
The two-branch homogeneous Cauchy formula is
\begin{equation}
 u(t)=\mathcal F^{-1}\!\left[\cos(t\omega)\widehat f
        +\frac{\sin(t\omega)}{\omega}\widehat g\right].
\end{equation}
Positive mass and speed ensure that the reciprocal frequency is a smooth
symbol of temperate growth. The formal construction proves the classical
equation, the initial position $f$, and the initial velocity $g$. For the
prepared velocity $\widehat g=-\ii\omega\widehat f$, the two-branch formula
reduces exactly to the positive-frequency solution. The proof does not make
that identification for general independent $f,g$. The Fourier-mode
uniqueness theorem concerns compared Schwartz histories with their stated
mode ODE identities and common Cauchy data. It is not an unrestricted forced
Green-function or local-energy uniqueness theorem.

\subsection{Quantitative rest-phase comparison and strong limit}

Define the rest-removed and nonrelativistic unitary evolutions by
\begin{align}
 U_c(t)&=\exp[-\ii t(H_c-mc^2I)/\hbar],\\
 U_{\rm NR}(t)&=\exp[-\ii tH_{\rm NR}/\hbar].
\end{align}
The imported Schr\"odinger propagator represents the latter exactly at the
library's time variable $\hbar t/(2m)$. To quantify the comparison, write
$a=mc^2$ and $q=c^2r^2$. Rationalizing the square root gives
\begin{align}
 \frac{q}{2a}-(\sqrt{a^2+q}-a)
 &=\frac{q^2}{2a(\sqrt{a^2+q}+a)^2},\\
 0\le E_{\rm NR}(r)-\widetilde E_c(r)
 &\le\frac{r^4}{8m^3c^2}.
 \label{eq:physical-kg-bound}
\end{align}
If the occupied Fourier support of $f$ lies almost everywhere in $r\le\kappa$,
then the Lipschitz bound on the unit-circle phase and the $L^2$ Fourier
isometry give the checked estimate
\begin{equation}
 \norm{(U_c(t)-U_{\rm NR}(t))f}_{2}
 \le \frac{|t|\kappa^4}{8\hbar m^3c^2}\norm{f}_{2}.
 \label{eq:l2-window-kg}
\end{equation}
The support condition is on the actual Fourier amplitude rather than on
all labels of a fixed grid. For a finite-radius Fourier cutoff $g$ of an
arbitrary $f\in\mathcal H$, unitarity bounds the omitted part:
\begin{equation}
 \norm{(U_c(t)-U_{\rm NR}(t))f}_{2}
 \le 2\norm{f-g}_{2}+\frac{|t|\kappa^4}{8\hbar m^3c^2}\norm{g}_{2}.
\end{equation}
The cutoffs converge in $L^2$. Given a fixed $f$, a fixed $T\ge0$, and any
positive tolerance, first choose $g$ approximating $f$, then take $c$ large
enough for the second term to be small uniformly for $|t|\le T$.
The machine-checked conclusion is therefore
\begin{equation}
 \lim_{c\to\infty}\sup_{|t|\le T}
 \norm{(U_c(t)-U_{\rm NR}(t))f}_{2}=0
 \quad\text{for each fixed }f\in\mathcal H.
\end{equation}
In Lean this is stated in explicit uniform epsilon-and-threshold form.
It is strong convergence uniformly on bounded time intervals, not a claim
of convergence in operator norm over every unit initial datum.

\subsection{Exact bridge to the previously derived continuum symbol}

The action-derived slow-time envelope previously used in the native continuum
readout is, in the angular wavevector $k$ and positive scale $h$,
\begin{equation}
  \frac{\sqrt{361+12h^2\norm{k}^2}-19}{h^2}.
\end{equation}
Under the algebraic comparison parameters
$m=19/12$, $\hbar=1$, $c=\sqrt{12}/h$, the general rest-subtracted relativistic
symbol equals this native expression exactly, because $mc^2=19/h^2$ and
$c^2\norm{k}^2=12\norm{k}^2/h^2$. The general nonrelativistic symbol then
agrees with $(6/19)\norm{k}^2$. The theorem identifies the existing continuum
symbol by a change of variables; it is not a claim that a physical speed
changes with spacing, nor does it establish a new general discrete-to-continuum
packet convergence theorem. The original action, its constants, and the
original theorem statements are unchanged.

\subsection{Verified source and claim status}

The exact merged owner source for this extension is
\href{https://github.com/gpartin/LeanKleinGordonDerivation/tree/0cc265760029c94e1af1b1c34e59a6cda7228b30}{\texttt{0cc265760029}} (full object ID in the link),
owner PR \href{https://github.com/gpartin/LeanKleinGordonDerivation/pull/34}{\#34}.
The directly verified tree is identical to the signed protected PR head
\href{https://github.com/gpartin/LeanKleinGordonDerivation/tree/d5b7bcdf59e0549d8b721e7e81fcdfab5c453cde}{\texttt{d5b7bcdf59e0}}.
It uses Lean and Mathlib 4.37.0 and Tau Ceti commit
\href{https://github.com/TauCetiProject/TauCeti/tree/8da081f38942c3b2b4930ac863f772106d6ef9d8}{\texttt{8da081f38942}}.
The exact direct-main proof run
\href{https://github.com/gpartin/LeanKleinGordonDerivation/actions/runs/53332272618}{53332272618}
completed the 10,195-job owner build and the separate 6,805-job bridge and
4,228-job localization verification; all 125 new Stage 25 axiom reports
contained only the standard Lean axioms. The corresponding discovery check
\href{https://github.com/gpartin/LeanKleinGordonDerivation/actions/runs/53332273229}{53332273229}
also passed. No new LeanPool acceptance of this extension or Tau Ceti upstream
acceptance is asserted in this manuscript. The earlier accepted lattice
results retain their separate published references and scope.

The principal declarations are in the following namespace:
\begin{quote}\small\texttt{KleinGordonFormal.NonrelativisticLimit}\end{quote}
\begin{longtable}{p{0.51\linewidth}p{0.43\linewidth}}
\toprule
Declaration & Meaning\\
\midrule
\endhead
\path{relativistic_nr_gap_bounds} & Signed scalar energy discrepancy\\
\path{kgHamiltonian_selfAdjoint} and \path{kgHamiltonian_domain} & Actual self-adjoint operator and maximal domain\\
\path{positiveEvolution_initial_derivative} and \path{initial_derivative_implies_domain} & Exact strong initial derivative and converse\\
\path{kgDistribution_residual_eq_zero} & Full spacetime distributional equation\\
\path{classicalPositive_kg_equation} and \path{classicalCauchy_prepared_eq_positive} & Classical positive branch and prepared Cauchy comparison\\
\path{envelopeEvolution_eq_restPhase} and \path{nrEvolution_eq_schrodingerPropagator} & Exact operator identities\\
\path{spectral_window_bound} and \path{uniform_nr_limit} & Quantitative window estimate and uniform strong limit\\
\path{native_envelope_is_rescaled_relativistic} and \path{native_schrodinger_is_nrSymbol} & Exact previously derived continuum symbol specialization\\
\bottomrule
\end{longtable}

\section{Claim boundary and open problems}

\subsection{What is proved}

For one selected transverse linearized branch of the named Paper 45 v40.5 action, the formalization proves exact centered lattice modes, a normalized Klein--Gordon continuum readout, and a positive-frequency low-momentum rest-envelope limit whose finite sums satisfy the free Schr\"odinger equation. Independently, it proves that constructed exact native scalar evolutions near smooth standard Klein--Gordon references converge sitewise over fixed finite times under the displayed long-wave, timestep, and initial-error assumptions. Section~\ref{sec:extension} extends this with location-uniform reconstruction subject to sampled references and Lipschitz bounds, integrated perturbation control, nonlinear real-sector shadowing, local calibration, and conditional tail bounds for supplied harmonic profiles. Section~\ref{sec:l2-nr-extension} separately proves the general free continuum $L^2$ comparison; it does not remove these discrete hypotheses.

\subsection{What is not proved}

The formal result does not establish:
\begin{itemize}
  \item that every branch of the nonlinear v40.5 action obeys either continuum equation;
  \item convergence from every bounded or finite-energy lattice initial datum;
  \item convergence of arbitrary nonlinear v40.5 trajectories;
  \item a complete fixed-physical-scale interpolation theorem with an explicit lattice-spacing bridge;
  \item a propagating native massless sector from the Stage 6 formal control (the distinct Stage 17 substrate spring tangent is proved under its own hypotheses);
  \item a physical particle, Born rule, Hilbert-space quantization of the nonlinear action, interaction potential, or measurement theory;
  \item operator-norm nonrelativistic convergence or a forced Green-function/local-energy/finite-propagation result for the new continuum comparison;
  \item calibration of the native coordinates, rest gap, or coefficient $12$ to SI units;
  \item that the v40.5 action is unique, universally canonical, or a model of nature.
\end{itemize}

The lattice position and time used in these theorems remain external mathematical coordinates. The new local calibration compares prepared wave/clock patches and synchronized records; it does not establish an autonomous ruler, synchronization by signals, or physical units. The normalized spectral readout and the general native-coordinate evolution theorem are related but logically distinct results.

\subsection{Next formal gates}

The next controlled developments are:
\begin{enumerate}
  \item extend the spatial reconstruction theorem to a complete fixed-physical-scale interpolation and unit-calibration result;
  \item extend the small real-sector finite-time estimates to general coupled nonlinear data, and prove existence and stability of a supplied rotating core;
  \item classify additional linearized polarizations and backgrounds beyond the new substrate tangent;
  \item extend the prepared local calibration to autonomous clocks, rulers, signal synchronization and sources before assigning physical units or general observational meaning; and
  \item formalize any later Madelung, Hamilton--Jacobi, kinetic, or fluid limits as separate downstream gates with their own regularity and closure assumptions.
\end{enumerate}

\section{Conclusion}

The original fourteen-stage formalization provides a machine-checked bridge from the Paper 45 v40.5 two-field C19 action to two scoped continuum equations. The selected tangent supplies a rest gap $19^2$ and a weighted C19 spatial coefficient $12$. After an explicit normalization, finite limiting mode sums satisfy the Klein--Gordon equation. Positive-frequency selection, rest-phase removal, and parabolic scaling then produce the free Schr\"odinger coefficient $6/19$ with a proved remainder bound. A separate stability-consistency chain extends the Klein--Gordon approximation beyond plane waves to smooth non-plane-wave reference families over fixed finite times.

The new controlled nonlinear shadow and localization results, and the positive and negative reconstruction results, sharpen these claims without establishing general nonlinear convergence or a nonlinear particle. The result is therefore stronger than a numerical resemblance or a postulated continuum dispersion, but narrower than a physical particle or universal continuum theory. Its value lies in the explicit dependency chain, error accounting, reproducibility, and claim boundary. Edition 2.1 adds a separately proved general free scalar continuum result, quantitatively linking positive-frequency relativistic evolution with the imported Schr\"odinger evolution and identifying the previously derived continuum symbol as a special case. This is not experimental validation or unrestricted lattice convergence.

\appendix

\section{Reproduction commands}

For the archived edition 2.0, from a clean checkout of the historical cited commit:
\begin{lstlisting}[style=leanstyle]
git clone https://github.com/gpartin/LeanKleinGordonDerivation.git
cd LeanKleinGordonDerivation
git checkout 657986684051b36c55a484bf159f876ddc015287
python scripts/verify_release.py
\end{lstlisting}
The archived edition 2.0 pinned Lean toolchain is 4.36.0, with all dependency revisions recorded in \path{lake-manifest.json}.

For the separate localization extension and the independent shared-action bridge, respectively:
\begin{lstlisting}[style=leanstyle]
python Localization/verify.py PATH_TO_LOCAL_LEANPOOL_CHECKOUT
python Bridge/verify.py
\end{lstlisting} The former pins the upstream graph-estimate proof blob. The owner workflow passed at the cited commit; the extension is independently reviewed and merged in LeanPool. The preceding reproduction receipt refers to edition 2.0. For edition 2.1, the exact merged source and direct main receipt are in Section~\ref{sec:l2-nr-extension}; the new reproduction command uses its existing Lean 4.37.0 pins:
\begin{lstlisting}[style=leanstyle]
git checkout 0cc265760029c94e1af1b1c34e59a6cda7228b30
python scripts/verify_release.py
\end{lstlisting}

\clearpage
\section{Compact theorem-to-equation map}

\begin{longtable}{>{\raggedright\arraybackslash}p{0.43\textwidth} >{\raggedright\arraybackslash}p{0.49\textwidth}}
\toprule
Formal module & Principal mathematical role\\
\midrule
\endfirsthead
\toprule
Formal module & Principal mathematical role\\
\midrule
\endhead
\path{KleinGordon001RootAction.lean} & v40.5 action, C19 geometry, incident-star variation, and stationary vacuum\\
\path{KleinGordon002ScalarTangent.lean} & Selected transverse action-derived scalar tangent\\
\path{KleinGordon003LatticeDispersion.lean} & Exact centered lattice modes and signed frequencies\\
\path{KleinGordon004Continuum.lean} & C19 moment, normalized readout, and spatial/time errors\\
\path{KleinGordon005Operator.lean} & Klein--Gordon finite-mode operator identity\\
\path{KleinGordon006MasslessCorollary.lean} & Formal mass-zero control and native zero-$\chi$ comparison\\
\path{KleinGordon007Certificate.lean} & Cumulative Klein--Gordon certificate\\
\path{KleinGordon008SchrodingerLimit.lean} & Rest-envelope decomposition and low-momentum symbol limit\\
\path{KleinGordon009SchrodingerOperator.lean} & Schr\"odinger equation and finite-mode convergence\\
\path{KleinGordon010Certificate.lean} & Joint Klein--Gordon/Schr\"odinger certificate\\
\path{KleinGordon011GeneralStability.lean} & Arbitrary-state force and one-step stability bounds\\
\path{KleinGordon012GeneralConvergence.lean} & Iterated residual-driven finite-time estimate\\
\path{KleinGordon013SmoothConsistency.lean} & Taylor defects, Hessian bridge, C19 isotropy, and combined bound\\
\path{KleinGordon014EvolutionConvergence.lean} & Constructed native evolution and smooth-reference convergence\\
\path{PublicationAudit.lean} & Publication theorem and kernel-axiom audit entry point\\
\bottomrule
\end{longtable}

\section{Zenodo metadata summary}

\begin{description}[leftmargin=2.0in,style=nextline]
  \item[Suggested title] A Lean Verified Derivation of Klein--Gordon and Schr\"odinger Limits from a Two Field C19 Lattice Action
  \item[Creator] Greg D. Partin, ORCID 0009-0004-0327-6528
  \item[Resource type] Preprint
  \item[Previous papers] \href{https://doi.org/10.5281/zenodo.25028151}{10.5281/zenodo.25028151}; \href{https://doi.org/10.5281/zenodo.25644362}{10.5281/zenodo.25644362}; \newline \href{https://doi.org/10.5281/zenodo.25905923}{10.5281/zenodo.25905923}
  \item[Source repository] \url{https://github.com/gpartin/LeanKleinGordonDerivation}
  \item[Version] 2.2 (terminology correction only; the mathematical statements and proofs of edition 2.1 are unchanged)
  \item[Keywords] Lean 4; formal verification; Klein--Gordon equation; Schr\"odinger equation; lattice field theory; C19 geometry; continuum limit; finite-difference convergence
\end{description}

\paragraph{LeanPool acknowledgment and contributor provenance.} The author thanks the LeanPool maintainers and reviewers for formal-source review, integration and reproducibility checks. Formal verification concerns the mathematical statements under their stated hypotheses; it does not constitute journal peer review, experimental validation or endorsement of the physical model. We specifically credit the documented LeanPool review revisions by Vasily Ilin (GitHub: Vilin97) in PR 1264: derivation of C19 bond-Hessian compatibility from joint spatial C2 regularity and tightening of the evolution-convergence proof and assumptions. The original reviewer-credit and Michel Hua attribution above remain unchanged. The current accepted proof is \href{https://github.com/LeanPool/lean-pool/pull/1853}{LeanPool PR 1853}, merged 2027-01-02 (UTC), \href{https://github.com/LeanPool/lean-pool/commit/00fd2b825e678fd2f54b117be4b64331a7b31283}{immutable merge 00fd2b82}. Documented reviewer source: \href{https://github.com/LeanPool/lean-pool/commit/f298eee6ac33c2a3b0d644a5bc6b6d5eafbdf040}{f298eee6}, \href{https://github.com/LeanPool/lean-pool/commit/b6491d51ade21b5183244c47e54e75335b6a727d}{b6491d51}. This acknowledgment-only edition changes neither the mathematical statements nor the source pins of the earlier manuscript.

\end{document}